\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[left=29mm,right=29mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{164C5F}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={An upper bound for the second-moment constant of the Erdos-Hooley Delta-function},pdfauthor={Scott Leibrand}]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo15\fi
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\PD}{\mathrm{PD}}

\newtheorem{theorem}{Theorem}

\newcommand{\sect}[1]{\section{\textcolor{ink}{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries An upper bound for the second-moment constant\\[4pt]
of the Erd\H os--Hooley Delta-function\par}
\medskip
{\small Directed by Scott Leibrand \quad $\cdot$ \quad Revision 2, 30 December 2026\par}
\end{center}

\begin{abstract}
We improve the upper bound for the second-moment coefficient from $2.71$ to $1.133$. Two polynomials serve different purposes. A degree-14 majorant controls a two-frequency integral. A bounded odd polynomial detects cancellation when a single part of a random partition exceeds half the mass. Lean proves the analytical reduction to a finite certificate. Two external programs check all $78{,}004{,}224$ rectangles using integer arithmetic.
\end{abstract}

\sect{The coefficient}
For $w>0$, write
\[
 \Delta_w(n)=\sup_{u\in\R}\#\{d\mid n:u<\log d\le u+w\},
 \qquad \sum_{n\le x}\Delta_w(n)^2\sim c\,w^2 x\log x .
\]
Here the divisors are positive and $w$ is fixed as $x\to\infty$.
\begin{theorem}\label{main}
The coefficient satisfies $c<1.133$.
\end{theorem}
Yoon \cite[Proposition 4.5(a)]{Y} proved the unit-width equivalent including the coefficient formula. An independent Lean proof for all fixed widths \cite{L} gives $c\ge3/(\pi^2(3/2-\log 2))>0.37672738$. We use the known formula. With $P\sim\PD(0,4)$ in two-parameter notation, let $g$ be the continuous density of the sum of a random subset of its parts, conditional on $P$. The choices are independent fair bits. In size-biased order the partition is obtained by successively removing an independent $\mathrm{Beta}(1,4)$ fraction of the remaining mass. Extend $g$ by zero outside $[0,1]$. Then
\begin{equation}\label{law}
 M=\|g\|_\infty,\qquad m=\E M^2=\pi^2 c<\infty .
\end{equation}
The formula follows from \cite{Y} with $f=1$, $z=1$, $q=2$, $\theta=4$. At $t=1/p$ the local factor is $(1-t)^4\sum_{j\ge0}(j+1)^2t^j=1-t^2$, giving $1/(\Gamma(4)\zeta(2))=1/\pi^2$.

For angular frequency $t$ put $Z_P(t)=\prod_i|\cos(tP_i/2)|$. This is the modulus of the conditional characteristic function, by taking limits of finite products. The Fourier inversion result of \cite{L} gives almost surely
\[
 M\le A(P)=\frac{1}{2\pi}\int_\R Z_P(t)\dd t<\infty.
\]
Our task is to control the \emph{second moment} of this integral. We retain both frequencies on the same partition. Their dependence near the diagonal will enter the bound explicitly.
\medskip\hrule\smallskip
{\footnotesize\noindent\textbf{Research disclosure.} OpenAI Codex (GPT-6.3 Astra) generated the mathematical arguments, manuscript, code and Lean proofs. Scott Leibrand directed the research and accepts responsibility for publication. The automated checks described here do not constitute human peer review.\par}
\newpage
\sect{A Laplace transform of the first break}
Fix $t,u\in\R$. For $x>0$ set
\[
 k(x)=|\cos(tx/2)\cos(ux/2)|,\quad
 C(x)=x^3\E[Z_P(tx)Z_P(ux)] .
\]
All products are measurable limits, bounded by one. Conditional on the first fraction $v$ in size-biased order, the remaining partition divided by $1-v$ has the original law. The two products share this residual partition. Integrate the first factor $k(xv)$ against $4(1-v)^3\dd v$ and put $y=xv$. This gives
\begin{equation}\label{vol}
 xC(x)=4\int_0^x k(y)C(x-y)\dd y.
\end{equation}
For $a>0$ define
\[
 F(a)=\frac16\int_0^\infty e^{-ax}C(x)\dd x,\quad
 G(a)=a^4 F(a),\quad L(a)=\int_0^\infty e^{-ay}k(y)\dd y .
\]
Here $0\le G\le1$ since $C(x)\le x^3$. Differentiation of $F$ is justified locally by the integrable majorant $x^4 e^{-ax/2}/6$. By \eqref{vol} and the Laplace transform of a convolution,
\begin{equation}\label{ode}
 F'=-4LF,\qquad G'(a)=4(1/a-L(a))G(a).
\end{equation}

\paragraph{Normalization.} Write $F_{t,u}$ to display the frequency parameters. Tonelli's theorem and the substitution $s=tx$ give
\begin{align*}
 \int_{\R^2} F_{t,u}(1)\dd t\dd u
 &=\frac16\int_0^\infty x^3 e^{-x}\E\left[\left(\int_\R Z_P(tx)\dd t\right)^2\right]\dd x\\
 &=\frac{4\pi^2}{6}\E[A^2]\int_0^\infty x e^{-x}\dd x
 =\frac{2\pi^2}{3}\E[A^2].
\end{align*}
These equalities hold initially for extended nonnegative integrals. It follows from \eqref{law} that
\begin{equation}\label{goal}
 c\pi^4\le\frac32\int_{\R^2} F_{t,u}(1)\dd t\dd u .
\end{equation}
The integrand is invariant under both sign changes and exchange of coordinates. Thus the plane costs eight times the sector $0<u<t$. Below we improve the left side by recovering a loss from absolute values.

\newpage
\sect{A two-frequency envelope}
Set $a_0=2/3$, $b=7/18$, $d=1/18$ and $P_0(v)=a_0+b\cos v-d\cos(2v)$. For $r=|\cos(v/2)|$,
\[
 P_0(v)-r=(1-r)(r+2)(2r-1)^2/9\ge0.
\]
Both factors are nonnegative, so $k(y)\le P_0(ty)P_0(uy)$. Expand the product as $1+\sum h(\cos(wy)-1)$ using $P_0(0)=1$. The following table lists $-648h$ for each frequency, with both signs counted separately even at coincidences.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
$w$ & $t,u$ & $2t,2u$ & $t\pm u$ & $2t\pm2u$ & $2t\pm u,t\pm2u$\\
\midrule
$-648h$ & $-168$ & $24$ & $-49$ & $-1$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
Integrate the entire polynomial against $e^{-ay}$, using the real part of $(a-iw)^{-1}$. This yields
\[
 L(a)\le \frac1a+\sum h\left(\frac{a}{a^2+w^2}-\frac1a\right).
\]
The last sum is $B'(a)/4$ for $B(a)=2\sum h\log(1+(w/a)^2)$. By \eqref{ode}, $G(a)e^{B(a)}$ is nondecreasing for $a\ge1$. Its upper limit is at most one since $G\le1$ and $B(a)\to0$. We conclude that
\begin{equation}\label{envelope}
 F_{t,u}(1)\le U(t,u)=\min(1,e^{-B(1)}).
\end{equation}
The table makes the stated symmetries explicit.

\paragraph{Decay.} Put $[w]=\sqrt{1+w^2}$. Each harmonic contributes the factor $[w]^{-4h}$ to $e^{-B(1)}$. In the sector $0<u<t$, use $[2t]\le2[t]$ and likewise for $u$, $[2(t\pm u)]\ge[t\pm u]$, and $[w]\le2[t+u]$ for the four frequencies in the last column. Thus
\[
 U(t,u)\le2^{38/81}[t]^{-8/9}[u]^{-8/9}[t-u]^{-25/81}[t+u]^{-11/81}.
\]
Using $[t+u]\ge t$ and dropping the ones inside the other brackets gives
\[
 U(t,u)\le 1.39\,t^{-83/81}u^{-8/9}(t-u)^{-25/81}.
\]
Both endpoint singularities are integrable, and the diagonal factor supplies decay needed for the outer integral.
\newpage
\sect{Integration and certificate}
Take $T=2^{45}$. On $u\le t/2$ bound $(t-u)^{-25/81}$ by $(5/4)t^{-25/81}$, and on $u\ge t/2$ bound $u^{-8/9}$ by $2t^{-8/9}$. The inequalities on powers of two here and on the previous page follow by taking 81st powers. Extend each remaining inner integral to $(0,t)$. We get
\[
 \int_T^\infty\int_0^t U(t,u)\dd u\dd t
 \le 1.39\left(\frac54\cdot9+2\cdot\frac{81}{56}\right)
 \int_T^\infty t^{-11/9}\dd t <0.09
\]
since the final integral equals $(9/2)2^{-10}$. This is the only region where we use the quadratic envelope of the first version \cite{V}.

\paragraph{Improving the compact region.}
Let $D$ be the degree-14 polynomial for which $R(x)=D(2x^2-1)$ agrees with $x$ at $1$ and has value $x$ and derivative $1$ at
\[
 x\in\{10,31,50,67,81,91,98\}/100.
\]
These conditions determine $D$ by Hermite interpolation in $2x^2-1$. In \texttt{Major.lean}, $R(x)-x$ factors as $1-x$ times the seven squared differences and a polynomial with positive coefficients, hence is nonnegative on $[0,1]$. Write $D(\cos t)=\sum_{i=0}^{14}d_i\cos(it)$. Use this majorant for each absolute cosine and repeat the Laplace comparison with
\[
 (h,w)=(d_i d_j/2,it\pm ju),\qquad 0\le i,j\le14 .
\]
Here $i,j$ are integer indices. Keep both signs even when frequencies coincide. The constant pair contributes zero to $B$. Denote the new envelope by $U_D$.

\paragraph{A finite cover.}
Set $v=t-u$ and enlarge the compact triangle to $[0,T]^2$ in $(u,v)$. On both axes subdivide $[0,1]$ and each $[2^j,2^{j+1}]$, $0\le j<45$, into 192 equal intervals. For each rectangle sum upper bounds for
\[
 -d_i d_j\log(1+((i\pm j)u+iv)^2).
\]
Take the largest absolute frequency for a positive multiplier and the smallest for a negative one, including zero when the affine range crosses zero. Exponentiate and cap at one. The next section describes the outward rounding. The resulting height times area sum is at most $10.155731$.
\newpage
\sect{Recovering cancellation}
Suppose a part $p>1/2$ occurs. The two copies of the residual density lie on $[0,1-p]$ and $[p,1]$. We exploit this geometry without taking a limit of Fourier series.

Let $J$ be the odd polynomial of degree at most 17 with $J(1)=1$ and $J(x)=1$, $J'(x)=0$ at $x=0.31,0.59,0.81,0.95$. The exact rational polynomial in \texttt{Dual.lean} satisfies $|J|\le1$ on $[-1,1]$. Indeed $1-J$ factors on $[0,1]$ into $1-x$, the four squared differences and a polynomial with positive coefficients. Nonnegative expansions in the two endpoint distances on each half interval give $J\ge0$ there. Write
\[
 J(\cos t)=\sum_{n=0}^8 a_n\cos((2n+1)t),\qquad a_0>1.262.
\]
Multiply the Fourier inversion integrand at $y+p/2$ by $J(\cos(tp/2))$ in angular frequency $t$. Its integral, with the inversion normalization, has absolute value at most $A$. Expanding each cosine gives
\[
 \sum_{n=0}^8 a_n\frac{g(y-np)+g(y+(n+1)p)}2 .
\]
For $0\le y\le1-p$ all terms beyond the first vanish and $g(y+p)=g(y)$. Taking the supremum gives $A\ge1.262M$. The formal proof takes rational test points and uses continuity to avoid choosing a measurable maximizer.

\paragraph{How often does the gain apply?}
Use the largest-part deletion identity from the lower-bound work \cite{B}, reproduced in the supplement. In size-biased sampling a part of size $p$ is selected with probability $p$. There is at most one part above $1/2$. Removing the selection bias costs $1/p$, and the conditional squared peak is the fresh residual squared peak divided by $4(1-p)^2$. Thus for the event $E$ of a majority part,
\[
 \E[M^2{\bf1}_E]=m\int_{1/2}^1\frac{4(1-p)^3}{4p(1-p)^2}\dd p
 =m(\log 2-1/2).
\]
Consequently $\E A^2\ge [1+(1.262^2-1)0.19314]m$. Using the plane normalization and $m=\pi^2 c$ gives
\[
 \boxed{\displaystyle c\le
 \frac{12(10.155731+0.09)}{\pi^4[1+(1.262^2-1)0.19314]}<1.133.}
\]
\newpage
\sect{Integer certificate and verification boundary}
For each term replace the signed multiplier $-d_i d_j$ by its ceiling in units of $10^{-9}$. This is safe because the exact logarithm is nonnegative. Use base two throughout the calculation, including exponentiation. If the selected absolute frequency is $f/192$, write $y=f^2+192^2$. Choose $s$ with $z=\lfloor y/2^s\rfloor$ in $[8192,16384)$. Put $L(z)=\lfloor\log_2(z^{512})\rfloor$, computed by bit length. Bounds for $512\log_2(y/192^2)$ are
\[
 512(s-2)+
 \begin{cases}
 L(z)-L(9216)-1 &\text{below},\\
 L(z+1)-L(9216)+1 &\text{above}.
 \end{cases}
\]
Indeed $192^2=4\cdot9216$. Multiply the appropriate bound by the signed integer weight, reversing the choice for negative weights. For the resulting sum $S$, let $k=\lfloor\max(0,-S)/10^9\rfloor$. Writing $-k=512q+r$, $0\le r<512$, use the height $2^{q-24}\lceil 2^{24+r/512}\rceil$. Integer powers certify all root roundings. The two enumerations give the same total
\[
 \frac{883981780943121071106995023}{87042659012253300578844672}<10.155731.
\]
The first program visits cells and then harmonics. The second processes entire rows per harmonic, reads the coefficients from a different Lean definition and uses a separate range and root calculation. They share the mathematical rounding rule.

\texttt{Mesh.Certificate.result} proves the stated limit and strict upper bound given a finite cover with the specified endpoint tests and budget. The 40 modules build on the 109 modules of \cite{L}. The certificate construction and exhaustive enumeration run outside Lean. No simulations or estimates for overlapping peaks enter the result. The supplement includes the exact coefficients, code, replay instructions and arithmetic limits.

\end{document}